\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A quantitative improvement of the ion-sphere gap in the three-dimensional Lieb-Oxford inequality},pdfauthor={yong Li}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\dd}{\,d}
\newcommand{\ve}{V_{\rm ee}}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\LO}{C_{\rm LO}}
\newcommand{\ind}{\mathbf{1}}
\allowdisplaybreaks[2]
\title{A quantitative improvement of the ion-sphere gap\\in the three-dimensional Lieb--Oxford inequality}
\author{yong Li\thanks{Human submitting contributor. ORCID: \href{https://orcid.org/0009-0001-6056-1315}{0009-0001-6056-1315}. The mathematical research and text were primarily AI-generated. The contributor reports no personal understanding of the proof. See the disclosure at the end.}}
\date{15 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We give a proof of the universal upper bound
$\LO\le (9/10-6\cdot10^{-7})(4\pi/3)^{1/3}$.
We use the screening identity and charge-level estimates of P\'alsson
(arXiv:2612.12980v1), who obtained the decrement $3\cdot10^{-23}$ in
this normalization. A two-level covariance estimate leaves the entire
Jensen remainder up to charge $(4/7)^3$ available. We use it to control
density oscillations and excess mass on the radius scale of each
particle. A volume comparison for cells of unequal radii forces a
nearest-neighbour deficit, and growth of mass in nested tangent balls
turns this deficit into overlap energy. The numerical comparisons are
specified by finite rational inequalities. The estimate does not
determine the sharp constant.
\end{abstract}

\section{Statement and strategy}

Let $P$ be any probability law on $(\R^3)^N$, $N\ge1$, with sum of
its one-coordinate marginals $\rho(x)\dd x$. In ordinary atomic units put
\[
 D[\rho]=\tfrac12\iint\frac{\rho(x)\rho(y)}{|x-y|}\dd x\dd y,\quad
 \ve=\E_P\sum_{i<j}|x_i-x_j|^{-1},\quad I=\int\rho^{4/3}\dd x .
\]
The smallest coefficient in $D[\rho]\le\ve+\LO I$, uniformly in $N,P$,
is the Lieb--Oxford constant. This formulation includes the position
laws of quantum states and makes no assumption on spin or statistics.

\begin{theorem}\label{main}
For every such law with $I<\infty$,
\[
 D[\rho]\le \ve+
 \left(\frac9{10}-6\cdot10^{-7}\right)
 \left(\frac{4\pi}{3}\right)^{1/3} I .
\]
In particular $\LO<1.450791791420$.
\end{theorem}

For context see Lieb and Oxford \cite{LO} and Lewin, Lieb and Seiringer
\cite{LLS}. The body-centred cubic trial construction \cite{bcc}
gives a lower bound of about $1.44423$. Our comparison is specifically
with Theorem 2 of P\'alsson \cite{P}, not a claim to attain the
crystal value. We rely on intermediate results of \cite{P}, but not
its final variance or packing inequalities. We estimate only one
nearest-neighbour cone per particle and drop the remaining field
energy; these are significant losses.

\paragraph{Units.}
Set $c=(3/(4\pi))^{1/3}$ and write the physical coordinate as $cx$.
Use $d\nu(x)=c^3d^3x$, so $\nu(B_r)=r^3$, and denote the pulled-back
density by the same letter. Below $D,\ve$ have kernel $|x-y|^{-1}$
in the new coordinates and equal $c$ times their physical values.
$I=\int\rho^{4/3}\dd\nu$ is unchanged. Angular measures $d\omega$
on the sphere are probabilities, so $d\nu=3r^2dr\dd\omega$.
Until the last approximation assume that $\rho$ is strictly positive
and Schwartz, and $\ve<\infty$. The sites are then distinct almost surely.
Decimals in inequalities denote exact rationals.

\section{Screening input and the retained charge interval}

Let $Q_r(y)=\int_{B_r(y)}\rho\dd\nu$, and define $r_s(y)$ by
$Q_{r_s(y)}(y)=s$ for $0<s<1$. Write $q_s=1/r_s$,
$\bar\rho_s$ for the \emph{surface} average of $\rho$ on this sphere,
$T=|\nabla r_s|^2$, $X=q_s^3/\bar\rho_s$, and
\[
 B(s)=\frac49\int_0^\infty\!\int G_s(Q_r(y))\dd\nu(y)\frac{dr}{r^5},
 \qquad G_s(q)=q^2-(q-s)_+^2 .
\]
Here and below $a_\pm=\max(\pm a,0)$. Set
\[
 A_4=\int q_s^4\dd\nu,\quad m_j=\int q_s^4(1-T)X^{j-2}\dd\nu,\quad
 Z(s)=\frac23\nabla_y\int_0^\infty \min(Q_r(y),s)\frac{dr}{r^2}.
\]
The field $Z$ takes values in $L^2(d\nu;\R^3)$.
We use the following inputs from \cite{P}, Supplemental Material,
Lemmas S1, S2 and S4, in particular (S4), (S11), (S36), (S41),
(S43) and (S44)--(S47):
\begin{equation}\label{inputs}
\begin{gathered}
 0\le T<1,\qquad m_0\le B\le I s^{2/3},\qquad B'=\tfrac23m_1,\qquad
 B''=-\tfrac29 A_4,\\
 B'''=\tfrac8{27}\int q_s^4 X\dd\nu,\qquad Z'(s)=\tfrac23\nabla q_s .
\end{gathered}
\end{equation}
The third derivative here is the equality before discarding a
direction-dependent term in the moment comparison of \cite{P}.
The derivative of $Z$ is a strong derivative, continuous locally by
the bound (S37) there. In particular, no singular part is lost below:
for $0<s<t<1$ the pointwise inverse-radius derivative (S42)
and Tonelli give
\[
 A_4(s)-A_4(t)=\tfrac43\int_s^t\int q_u^4 X_u\dd\nu\dd u,
 \qquad X_u=q_u^3/\bar\rho_u ,
\]
so $A_4$ and the combinations of $A_4,B,B'$ used below are locally
absolutely continuous.

Put $f(s)=(s^{-2/3}-1)/2$ on $(0,1)$, a probability density, and
\[
 D_0(s)=I-s^{-2/3}B(s),\qquad
 J=\tfrac32\int_0^1(f+f^2)(I s^{2/3}-B(s))\dd s
 =\tfrac98\int_0^1(1-a^4)D_0(a^3)\dd a .
\]
For $q\ge0$ let $g(q)=(1-\tfrac32q^{1/3}+\tfrac12q)\ind_{\{q<1\}}$.
For each configuration let $V_i$ be its ordinary nearest-site cell
and define
\[
 \phi_i(y)=\frac{g(Q_{|y-x_i|}(y))}{|y-x_i|},\qquad
 L_i=\frac16\int_{\R^3\setminus V_i}|\nabla\phi_i|^2\dd\nu,\qquad
 L=\sum_i L_i .
\]
By \cite{P}, (6), Lemmas S2--S3, (S12), (S25), (S27) and (S33),
\begin{equation}\label{energy}
 D-\ve\le \tfrac9{10}I-J+\tfrac38\Var_f Z-\E L.
\end{equation}
Indeed, the one-particle terms before the variance are
$\frac32\int(fB+f^2m_0)\dd s$, bounded by $9I/10-J$.
The largest residual potential at fixed $y$ belongs to a nearest site
wherever positive, by monotonicity in distance. Gradients vanish almost
everywhere on the zero sets. Our $L$ retains only the gradient part
of the overlap of \cite{P}; in (S27) the omitted overlap integrand is the
nonnegative product of the background density and $\phi_i$, and the
remaining field energy is nonnegative.

\begin{proposition}\label{reserve}
For $\tau=4/7$ and $J_{<}=\tfrac98\int_0^\tau(1-a^4)D_0(a^3)\dd a$,
\[
 \tfrac38\Var_f Z\le J-J_{<}.
\]
\end{proposition}
\begin{proof}
We use two linear combinations
\[
 U=A_4-\frac{2m_1}{s}+\frac{B}{s^2},\qquad
 E=\int q_s^4 sX\dd\nu-\frac{3m_1}{s}+\frac{2B}{s^2}.
\]
Write $b=\sqrt T$, $x=sX$ and put
\[
 d(b,x)=b^2+(1-b^2)(1-1/x)^2,\quad
 e(b,x)=b^2x+(1-b^2)(1-1/x)^2(x+2).
\]
Expanding shows that $U=\int q_s^4 d\dd\nu+(B-m_0)/s^2$ and
$E=\int q_s^4 e\dd\nu+2(B-m_0)/s^2$. Thus
$U\ge\|\nabla q_s\|_2^2$ and $E\ge0$. Differentiating by \eqref{inputs} gives
\begin{equation}\label{diff}
 \tfrac23 U-sU'=\tfrac43 E,\qquad
 (s^2D_0')'=\tfrac29 s^{4/3}U .
\end{equation}
Concavity and $B(0+)=0$ give $0\le sB'\le B$ and
$s^2D_0'\to0$ at zero. Integrating twice and using $D_0(0+)\ge0$ gives
\begin{equation}\label{Dlow}
 D_0(s)\ge\tfrac29\int_0^s t^{1/3}(1-t/s)U(t)\dd t .
\end{equation}
In particular $\int_0^{1/2} t^{1/3} U(t)\dd t<\infty$; on $[1/2,1)$,
$U$ is bounded since $U(s)/s^{2/3}$ is nonincreasing.
Hence $\int_0^1\sqrt{U(s)}\dd s<\infty$ by Cauchy--Schwarz.

For $s<t$, put $h=|\nabla q_t|/q_s^2$. Then $0\le h\le1$ since
$q_t\le q_s$ and $|\nabla r_t|\le1$. The scalar inequality
\begin{equation}\label{scalar}
 bh\le (1-\epsilon)d(b,x)+\epsilon h^2+\lambda e(b,x),
 \qquad \epsilon=29/100,\quad\lambda=4/25
\end{equation}
holds for $0\le b,h\le1$, $x>0$ (Appendix~\ref{poly}).
Multiplying by $q_s^4$ and integrating yields
\[
 (\nabla q_s,\nabla q_t)_{L^2}
 \le (1-\epsilon)U(s)+\epsilon U(t)+\lambda E(s).
\]
To integrate this inequality, let
\[
 \begin{split}
 F(s)&=\int_0^s f(t)\dd t=\tfrac32s^{1/3}-\tfrac12s,\qquad
 M(s)=\int_0^s F(t)\dd t=\tfrac98s^{4/3}-\tfrac14s^2,\\
 A(s)&=2F(s)(1/8-s+M(s)),\qquad C(s)=2(1-F(s))M(s).
 \end{split}
\]
Writing $Z$ as the integral of its derivative plus a constant,
the covariance of the two threshold indicators for $s<t$ is
$F(s)(1-F(t))$. The integrability just shown allows Fubini, so
\begin{align}
 \tfrac94\Var_f Z
 &=2\int_{0<s<t<1} F(s)(1-F(t))(\nabla q_s,\nabla q_t)_{L^2}\dd s\dd t
 \notag\\
 &\le\int_0^1 \big[((1-\epsilon)A+\epsilon C)U+\lambda A E\big]\dd s .
 \label{cov}
\end{align}
By \eqref{diff}, $U(s)=s^{2/3}\sigma([s,1])$ for a positive measure
$\sigma$, with $E(s)\dd s=\tfrac34s^{5/3}d\sigma(s)$ on $(0,1)$
and endpoint mass $\lim_{s\uparrow1}U(s)$ at 1. Here $A(1)=0$.
Decompose $U$ into layers $U_z(s)=s^{2/3}\ind_{\{s\le z^3\}}$
with respect to this measure in the variable $z^3$.
For a layer the right side of \eqref{Dlow} at $s=a^3$ is
$m^6(3-2m^3/a^3)/27$, $m=\min(a,z)$.
Thus a sufficient comparison for \eqref{cov}, for $0\le z\le1$, is
\begin{align}
 P(z)={}&\tfrac14\int_\tau^1 (1-a^4)m^6(3-2m^3/a^3)\dd a\notag\\
 &-\int_0^{z^3}((1-\epsilon)A(s)+\epsilon C(s))s^{2/3}\dd s
 -\tfrac34\lambda z^5 A(z^3)\ge0 .\label{layer}
\end{align}
Indeed the first term integrated against $\sigma$ is a lower bound for
$6(J-J_{<})$ by \eqref{Dlow} applied directly on $[\tau,1]$;
the other terms account for the right side of \eqref{cov}.
Tonelli applies separately to these nonnegative quantities.
Appendix~\ref{poly} verifies \eqref{layer}.
\end{proof}

\section{Density oscillations and excess mass}

Write $s_x=\rho(x)^{-1/3}$ for the local length (not a charge),
$z_x(u)=\rho(x+s_xu)/\rho(x)$, and let
\[
 \av{Y_i}=\frac1I\E\sum_i s_{x_i}^{-1}Y_i .
\]
This is a probability average: for $Y_i=Y(x_i)$ it equals
$I^{-1}\int\rho^{4/3}Y\dd\nu$.
Let $\mathcal A_r$ denote the volume average over a ball of radius $r$.
Write $h_t=(1-t^3\rho)_+$, $w_t=(t^3\rho-1)_+$, and, for
$\mathcal A=\mathcal A_{at}$, set
\[
 K_v=\mathcal A h_t^2-(\mathcal A h_t)^2,\qquad
 K_{\mathrm{tail}}=(\mathcal A h_t)^2-(\mathcal A h_t-\mathcal A w_t)_+^2 .
\]
Both are nonnegative. For $p\in\{v,\mathrm{tail}\}$ define
\[
 j_p=\frac1{2I}\int_0^\tau(1-a^4)\int_0^\infty
       \int K_p(y;a,t)\dd\nu(y)\frac{dt}{t^5}\dd a .
\]
Then $J_{<}/I=j_v+j_{\mathrm{tail}}$. Indeed, the constant-density identity
$\frac49\int_0^\infty G_s(r^3\rho)\,dr/r^5=s^{2/3}\rho^{4/3}$
follows by splitting at $r^3\rho=s$. In the spatial integral of this
expression we may insert $\mathcal A_r$. Subtract $B(s)$ and use
$G_s(q)=(s-q)_+^2+2sq-s^2$ inside the difference. The affine terms
cancel locally. Setting $s=a^3$, $r=at$ gives, for each $0<a<1$,
\[
 \int_0^\infty\!\int(K_v+K_{\mathrm{tail}})\dd\nu\frac{dt}{t^5}
   =\tfrac94 D_0(a^3),
\]
which gives the stated decomposition even on the restricted interval.

\subsection{Two directed bounds}
For $B_*\ge5/4$ define
\[
 P_{B_*}^{\pm}(x)=\int_{|u|<B_*}
 \frac{\big[\min(z_x(u),B_*^3/|u|^3)-1\big]_\pm^2}{|u|}\dd\nu(u),
 \qquad \eta=\frac{7\tau^3-3\tau^7}{4}.
\]
\begin{lemma}\label{osc}
For either sign,
$\av{P_{B_*}^{\pm}}\le V(B_*)j_v$, where
$V(B_*)=105 B_*^4/(4\eta)$.
\end{lemma}
\begin{proof}
The ball multiplier is $W(z)=3(\sin z-z\cos z)/z^3$, with $W(0)=1$.
Put $\sinc(z)=\sin(z)/z$ by continuity, and
\[
 M_\tau(z)=\tfrac12\int_0^\tau(1-a^4)(1-W(az)^2)\dd a .
\]
We claim for $z\ge0$ that
\begin{equation}\label{mult}
 2(1-\sinc(B_*z))\le\frac{35}{2\eta} B_*^2 M_\tau(z).
\end{equation}
The characteristic function $W^2$ corresponds to the difference
of first coordinates of two independent uniform points in the unit
ball. Its second and fourth moments are $2/5$ and $72/175$
(by integrating the density $3(1-u^2)/4$ of each coordinate).
Using $\cos u\le 1-u^2/2+u^4/24$ yields
\[
 M_\tau(z)\ge (2\eta/105)z^2(1-z^2/25),
 \qquad
 \frac3{35}\frac{\tau^5/5-\tau^9/9}{\tau^3/3-\tau^7/7}<\frac1{25}.
\]
For $z\le2.7$ and $v=B_*z\le3.375$, the alternating series gives
$2(1-\sinc v)\le v^2(1-v^2/20+v^4/840)/3$;
$(1/20-3.375^2/840)(5/4)^2>1/25$.
If $z\le2.7$ but $v\ge3.375$, the right side of \eqref{mult}
is at least $3.375^2(1-2.7^2/25)/3>8/3$, an upper bound on the
left since $\sinc v\ge-1/\pi$.
For $z\ge2.7$, $M_\tau(z)\ge M_\tau(2.7)$:
$W$ is positive and decreasing up to $\pi$ by radial integration of
$\sinc$, and for $u\ge\pi$,
$|W(u)|\le 3(1+\pi)/\pi^3<W(2.7)$.
The last strict comparison follows by truncating the series of
$W(2.7)$ after the negative term of degree ten.
The bound at $2.7$ therefore suffices.

Apply Plancherel to $h_t-1\in L^2$ and use $\sinc$ as the surface
multiplier. By \eqref{mult},
\[
 \int_0^\infty\!\int\!\int_{\mathbb S^2}
 |h_t(x)-h_t(x+B_*t\omega)|^2\dd\omega\dd\nu(x)\frac{dt}{t^5}
 \le\frac{35}{2\eta}B_*^2 Ij_v .
\]
Before any restriction on $t$, the squared positive and negative
parts have equal integrals by exchanging the endpoints and reversing
$\omega$. Keep one sign and restrict to $t\le s_x$.
With $r=B_*t/s_x$, the difference itself is
$(r/B_*)^3[\min(z_x(r\omega),B_*^3/r^3)-1]$.
The restricted integral is $I\av{P_{B_*}^\pm}/(3B_*^2)$,
proving the lemma.
\end{proof}

\subsection{Mass above the truncation}
Fix for the rest of the paper
\[
 B_*=\tfrac{17}5,\quad D_*=\tfrac34,\quad
 Z_+(x)=\sqrt{P_{B_*}^+(x)},\quad Z_-(x)=\sqrt{P_{5/2}^-(x)},
\]
\[
 e_x=\min\left\{D_*,\int_{|u|<2}
       (z_x(u)-(B_*/2)^3)_+\dd\nu(u)\right\}.
\]
Here $Z_\pm$ are scalars, distinct from the field $Z(s)$.
\begin{lemma}\label{tail}
We have
\[
 \av{\min(1/3,\,0.366 Z_++4e_x/9)}
 \le 0.008+4.4 V(B_*)j_v+64000j_{\mathrm{tail}} .
\]
\end{lemma}
\begin{proof}
For a fixed $x$ let $s=s_x$, $t=\theta s$, $2/B_*\le\theta\le1$
and $0<a<\tau$. Put
\[
 T_{\theta,a}(x)=s^{-3}\int_{B_{(B_*-a)t}(x)} K_{\mathrm{tail}}(y;a,t)\dd\nu(y).
\]
Changing from $\theta$ to $t$ and interchanging $x,y$ gives
\begin{equation}\label{fubini}
 \left\langle\int_{2/B_*}^1\!\!\int_0^\tau
 \frac{(1-a^4)T_{\theta,a}(x)}{2\theta^8(B_*-a)^3}
       \dd a\dd\theta\right\rangle\le j_{\mathrm{tail}} .
\end{equation}
In fact $s^{-7}\theta^{-8}d\theta=t^{-8}dt$, and for fixed $t,y$
the volume of admissible $x$ is at most $((B_*-a)t)^3$.

For $y$ in the integration ball, $B_{at}(y)\subset B_{B_*t}(x)$.
In local coordinates the density cutoff $B_*^3/|u|^3$ is then
at least $\theta^{-3}$. Thus the shortfall of $h_t$ below $1-\theta^3$
is bounded by $\theta^3[\min(z_x(u),B_*^3/|u|^3)-1]_+$.
Cauchy--Schwarz with weight $1/|u|$, using $|u|\le B_*\theta$ on
a ball of volume $(a\theta)^3$, gives
\[
 \gamma=\mathcal A_{at} h_t(y)\ge
 1-\theta^3-\theta^2\sqrt{B_*/a^3}\,Z_+(x).
\]
Take a subdensity $\xi$ of $(\rho-(B_*/2)^3\rho(x))_+$ on
$B_{2s}(x)$ with mass $e_x$, by proportional reduction. Then
$p=t^3\mathcal A_{at}\xi(y)\le\mathcal A_{at} w_t(y)$
and $p\le D_*/a^3$. For $0\le l\le1$,
\[
 K_{\mathrm{tail}}\ge \gamma^2-(\gamma-p)_+^2
 \ge p[2l\gamma-l^2D_*/a^3]_+ ,
\]
since the middle expression is the maximum of $2l\gamma p-l^2p^2$
on that interval.

Let $f_c(\theta,a)$ be the fraction of a ball of radius $v=a\theta$
at distance $2$ from zero inside the ball centred at zero of radius
$u=(B_*-a)\theta$. The overlap decreases with centre distance.
Integrating $p$ over the $y$-ball and dividing by $s^3$ gives at least
$e_x\theta^3 f_c(\theta,a)$ by Fubini. Consequently \eqref{fubini} gives
$\av{e_x\,\mathcal F(Z_+)}\le j_{\mathrm{tail}}$, where
\begin{align*}
 \mathcal F(z)=\int_{2/B_*}^1\!\!\int_0^\tau
 &\frac{(1-a^4) f_c(\theta,a)}{2\theta^5(B_*-a)^3}\\[-2pt]
 &{}\times\max_{0\le l\le1}
 \left\{2l(1-\theta^3-\theta^2\sqrt{B_*/a^3}\,z)
 -l^2 D_*/a^3\right\}\dd a\dd\theta .
\end{align*}
Appendix~\ref{sum} proves $\mathcal F(z)\ge10^{-6}(15.25-54z)_+$
for $z\ge0$.

For $c_1=0.366$, $d_1=4/9$, $z,e\ge0$ we have
\begin{equation}\label{absorb}
 \min(1/3,c_1z+d_1e)\le0.008+4.4z^2+64000e\,\mathcal F(z).
\end{equation}
At $e=0$ use $c_1^2<4(0.008)(4.4)$. If $c_1z<1/3$ it suffices
also to check the breakpoint $e=(1/3-c_1z)/d_1$ by linearity and
monotonicity thereafter. There the difference is at least
\[
 0.008+4.4z^2+(0.976-3.456z)(1/3-c_1z)/d_1-1/3>0.0088
\]
by completing the square. Average \eqref{absorb} and use
Lemma~\ref{osc}.
\end{proof}

\section{A packing estimate for variable radii}

The next comparison uses the simplex method of Rogers \cite{Rogers}.
The stronger separation hypothesis, rather than mere disjointness of
the balls, is important.

\begin{lemma}\label{cells}
Suppose finitely many centres $x_i$ and radii $r_i>0$ satisfy
$|x_i-x_j|\ge2\max(r_i,r_j)$ for $i\ne j$. Put $R=\sqrt{3/2}$.
The sets
\[
 D_i=\overline B_{Rr_i}(x_i)\cap
 \{y:|y-x_i|/r_i\le |y-x_j|/r_j\ \text{for all }j\}
\]
are disjoint up to null sets and satisfy $\nu(D_i)\ge r_i^3/\kappa$,
where $\kappa=\sqrt2(3\arccos(1/3)-\pi)<0.78$.
\end{lemma}
\begin{proof}
Ties lie on finitely many planes or spheres. Fix $i$ and normalize
$x_i=0,r_i=1$. For a neighbour $x_j=d u$, $|u|=1$, of radius $a$,
the required comparison is $2d\, y\cdot u\le d^2+(1-a^2)|y|^2$.
On $\overline B_R$ a sufficient condition is $y\cdot u\le h_j$, with
\[
 h_j=\begin{cases}d/(1+a),&a\le1,\\
 (d^2+(1-a^2)R^2)/(2d),&a>1 .
 \end{cases}
\]
For $a\le1$ use the triangle inequality when $|y|\le h_j$ and
substitute the lower bound $h_j$ for $|y|$ otherwise.
For $a>1$ substitute $R$ as an upper bound. Both give $h_j\ge1$;
in the second case the minimum at $d=2a$ is $(5a+3/a)/8$.

Suppose $y$ belongs to $k$ such planes, $1\le k\le3$.
Take the corresponding centres together with zero, $n=k+1$ points
of radii $a_j$ including $a_i=1$. For each neighbour,
$|x_j-y|^2=|y|^2+\delta_j$, with $\delta_j=h_j^2(a_j^2-1)$ if
$a_j\le1$ and $\delta_j=\frac32(a_j^2-1)$ otherwise.
The centroid identity and separation give
\[
 n|y|^2+\sum_{j\ne i}\delta_j
 \ge\frac1n\sum_{p<q}|x_p-x_q|^2
 \ge\frac{2(n-1)}n\sum_p a_p^2+
      \frac2n\sum_{p<q}|a_p^2-a_q^2| .
\]
Keeping only absolute differences involving $i$, the last expression
is at least $2(n-1)+\sum_{j\ne i}c_j(a_j^2-1)$ with
$c_j=2(n-2)/n\le1$ for $a_j\le1$, and $c_j=2$ otherwise.
Each such term dominates $\delta_j$, so $|y|^2\ge2(n-1)/n$.

Let $H$ be the intersection of the auxiliary half-spaces. Intersect
$H$ with bounded circumscribed polytopes decreasing to
$\overline B_R$ (take successively more tangent planes with dense
normals, starting with a cube). Each resulting polytope contains
the unit ball, and its facets, edges and vertices have distances from
zero at least $1,\sqrt{4/3},\sqrt{3/2}$ respectively. Indeed, a face
contained in any added tangent plane already has distance at least $R$;
otherwise use the preceding estimate on incident planes.

In each flag of facet, edge and vertex take the closest points
$p_1,p_2,p_3$ on these closed faces. The simplices with vertices
$0,p_1,p_2,p_3$ partition the polytope up to null sets: cone the facets
from zero and recursively cone each face boundary from its chosen point.
Even when the point is on the relative boundary, rays through relative
interior points have unique far endpoints, belonging to a single
boundary facet except on lower-dimensional cones. Degenerate simplices
do not contribute. By convex projection, $p_i\cdot p_j\ge |p_i|^2$
for $j\ge i$.

In a regular tetrahedron of edge two with vertex zero, let
$q_1,q_2,q_3$ be the midpoint of an incident edge, the centre of an
incident face containing that edge, and the tetrahedral centre.
Then $q_i\cdot q_j=|q_i|^2=2i/(i+1)$ for $j\ge i$. Thus
$|\sum t_i p_i|^2\ge|\sum t_i q_i|^2$ for nonnegative coefficients.
In barycentric coordinates the constant Jacobian cancels from volume
fractions. The fraction inside the unit ball is therefore at most
that for the reference simplex. The 24 congruent reference simplices
give fraction $\kappa$: the four unit sectors have solid angle
$3\arccos(1/3)-\pi$ each and the ordinary tetrahedral volume is
$2\sqrt2/3$. Each sector belongs to the six flags at its vertex,
since in a regular tetrahedron the flags order the barycentric
coordinates, and a point of a unit sector is nearest its own vertex.
Also $\kappa=2\sqrt2\arctan(\sqrt2/5)
<\frac45(1-2/75+4/3125)<0.78$ by the alternating series.
Summing and passing to the decreasing limit gives
$\nu(H\cap\overline B_R)\ge1/\kappa$.
Only this limit set need be contained in the weighted cell.
\end{proof}

Let $d_i$ be the nearest-neighbour distance ($+\infty$ for $N=1$),
$s_i=s_{x_i}$, and
\[
 \beta_i=\frac{d_i}{2s_i},\qquad b_i=\frac{(1-\beta_i^3)_+}{3}.
\]
Take $r_i=s_i\min(1,\beta_i)$ in Lemma~\ref{cells}. Its hypothesis is
automatic since $2r_i\le d_i$. These weighted cells are not the cells
$V_i$ defining the overlap. In local coordinates
$U_i=(D_i-x_i)/s_i\subset\overline B_R\subset B_{5/4}$,
the cutoff in $P_{5/4}^-$ does not change the negative deviation.
The tangent to $z^{4/3}$ at one and Cauchy--Schwarz give
\[
 \int_{D_i}\rho^{4/3}\dd\nu
 \ge s_i^{-1}\left[\nu(U_i)-\tfrac43\int_{U_i}(1-z_{x_i})_+\dd\nu\right]
 \ge s_i^{-1}\left[\frac{1-3b_i}{0.78}-\sqrt{3 P_{5/4}^-(x_i)}\right],
\]
where $\int_{B_R}|u|\dd\nu(u)=27/16$. Summing over disjoint cells,
taking expectation and using Lemma~\ref{osc} gives
\begin{equation}\label{pack}
 \frac{11}{150}\le\av{b_i}+0.78\sqrt{V(5/4)j_v/3}.
\end{equation}

\section{Overlap from nested tangent balls}

\begin{lemma}\label{ray}
Set $\delta_i=\min(1/3,0.366 Z_+(x_i)+4e_{x_i}/9)+2Z_-(x_i)^2$.
Then
\[
 s_i L_i\ge \frac{27}{256}(b_i-\delta_i)_+^4 .
\]
\end{lemma}
\begin{proof}
Suppress $i$ and write $x=x_i$, $s=s_i$, $e=e_x$,
$m=b_i-\delta_i$. Only $m>0$ needs proof. Then $e<D_*$,
$Z_-^2<1/6$, and neither upper cutoff in $e$ or $\delta_i$ is active.
Fix a nearest neighbour. For a ray $\omega$ with cosine
$\xi>1-m$ to that neighbour, put $r=\beta_i/\xi$.
We have $\xi>\beta_i$ since $(1-\beta_i^3)/3\le1-\beta_i$.
The ray beyond distance $sr$ from $x$ lies outside $V_i$ by the
bisector plane. Also
\[
 h=\frac{1-r^3}{3}\ge b_i-(1-\xi)>\delta_i,
\]
since $r^3(1-\xi^3)\le3(1-\xi)$.

In the variable $t$ denoting ball volume in local coordinates put
\[
 Q(t)=\int_{B_{t^{1/3}}(t^{1/3}\omega)} z_x(u)\dd\nu(u),
 \qquad p(t)=Q'(t)\ge0 .
\]
The balls are nested. A tangent ball of radius $a$ has
$\int |u|\dd\nu(u)=6a^4/5$ by integration in polar coordinates
(the radial endpoint is $2a(\omega\cdot n)_+$ in direction $n$).
Cauchy--Schwarz therefore gives
\begin{align*}
 Q(r^3)&\le r^3+\sqrt{6/5}\, r^2 Z_++e,\\
 Q((5/4)^3)&\ge(5/4)^3-\sqrt{6/5}\,(5/4)^2 Z_->1.
\end{align*}
Indeed the first ball lies in $B_2$, where the cutoff in $P_{B_*}^+$
is at least $(B_*/2)^3$ and the excess is covered by $e$.
The other ball lies in $B_{5/2}$, where the negative deviation
is unaltered.

An additional bound on the radial derivative is
\begin{equation}\label{shell}
 \int_0^{(5/4)^3}(1-p(t))_+^2\dd t\le 2 Z_-^2 .
\end{equation}
Differentiating the moving ball integral gives the probability
measure $\lambda_t$ on its boundary parametrized by
$u=t^{1/3}(\omega+n)$ with density $(1+\omega\cdot n)\dd n$,
where $dn$ is normalized surface measure. Indeed the normal velocity
is $(1+\omega\cdot n)/(3t^{2/3})$. Thus $p(t)=\int z_x\dd\lambda_t$,
and $\int |u|\dd\lambda_t=(8/5)t^{1/3}\le2$ on this interval.
Apply Cauchy--Schwarz to $\int(1-z_x)_+\dd\lambda_t$ with weight
$1/|u|$ and integrate in $t$. The measure $\int\lambda_t\dd t$ is
volume on the final ball, as follows by testing the moving ball
identity on continuous functions. This proves \eqref{shell}.

Write $v=(1-Q(r^3))/3$. The first ball bound gives $v>0$ since
$\sqrt{6/5}/3<0.366$ and $h>\delta_i$. Choose $R_0\in(r,5/4)$
with $Q(R_0^3)=1$. Put $G(u)=g(Q(u^3))$.
Expansion of a square and $G(R_0)=0$ yield
\[
 \int_r^{R_0} u^2\left|\frac{d}{du}\frac{G(u)}u\right|^2\dd u
 =\frac{G(r)^2}{r}+\int_r^{R_0}|G'(u)|^2\dd u .
\]
Since $g''(q)=q^{-5/3}/3$ on $(0,1)$, $g(q)\ge(1-q)^2/6$
and $-g'(q)\ge(1-q)/3$ there. The boundary term is at least
$9v^4/(4r)$. With $a(t)=(1-Q(t))/3$ the integral term is at least
\[
 3r^2\int_{r^3}^{R_0^3} a(t)^2 p(t)^2\dd t
 \ge\tfrac94 r^2 v^2 (v-\tfrac32 Z_-^2).
\]
Here $p^2\ge\tfrac34p-\tfrac9{16}(1-p)_+^2$ for $p\ge0$
(for $p\le1$ the difference is $(5p-3)^2/16$),
$\int a^2p\dd t=v^3$ on this interval, and \eqref{shell} controls
the negative term since $0\le a(t)\le v$.

Let $w=v-\tfrac32Z_-^2$ and $X_0=h-\delta_i$. Then
\[
 w\ge h-0.366r^2Z_+-e/3-\tfrac32Z_-^2
 \ge h-\max(r^2,3/4)\delta_i\ge X_0>0.
\]
The radial integral is thus at least $\tfrac94(r^2w^3+w^4/r)$.
If $r^2\ge3/4$ this is at least $27X_0^3/16$.
Otherwise $w\ge(h+3X_0)/4$, so $w^4\ge hX_0^3$ and
$r^2+h/r=(2r^2+1/r)/3\ge2^{-1/3}>3/4$, with the same conclusion.
The physical scaling in $s_i L_i$ cancels, leaving a factor $3/6$
from radial volume and $1/2$ from the cosine law. Dropping angular
derivatives gives
\[
 s_i L_i\ge\frac14\int_{1-m}^1\frac{27}{16}
       (m-1+\xi)^3\dd\xi=\frac{27}{256}m^4 .
\]
\end{proof}

\section{Conclusion}
\begin{proof}[Proof of Theorem~\ref{main}]
Write $\ell=\E L/I=\av{s_i L_i}$. By \eqref{pack}, Lemmas
\ref{osc}, \ref{tail}, \ref{ray} and H\"older's inequality,
\begin{align*}
 \frac{11}{150}
 &\le 0.008+[4.4V(17/5)+2V(5/2)]j_v+64000j_{\mathrm{tail}}\\
 &\hspace{12mm}{}+0.78\sqrt{V(5/4)j_v/3}+(256\ell/27)^{1/4}\\
 &\le0.008+56200j_v+64000j_{\mathrm{tail}}+6.5\sqrt{j_v}+(256\ell/27)^{1/4}.
\end{align*}
Here $\eta>0.3115$ suffices. With $a=0.00045$ and $t=1/30$, use
\[
 6.5\sqrt{j_v}\le3.25(a+j_v/a),\qquad
 (256\ell/27)^{1/4}\le3t/4+64\ell/(27t^3).
\]
Since $56200+3.25/a<64000$ and $64/(27t^3)=64000$, if
$j_v+j_{\mathrm{tail}}+\ell\le6\cdot10^{-7}$ then
\[
 \frac{11}{150}\le0.008+3.25a+3t/4+64000(6\cdot10^{-7})
 =0.0728625<\frac{11}{150},
\]
a contradiction. Combining \eqref{energy} and Proposition~\ref{reserve}
gives $D-\ve\le(0.9-6\cdot10^{-7})I$ in normalized units.

For general $\rho\in L^1\cap L^{4/3}$ we need only consider $\ve<\infty$.
Condition on all coordinates lying in
$\{|x|\le n,\ \rho(x)\le n\}$, choosing a measurable version of $\rho$.
The event probabilities $p_n$ tend increasingly to one. For all sufficiently
large $n$ the conditional summed densities $\rho_n$ are bounded and
compactly supported, and $p_n\rho_n\uparrow\rho$ almost everywhere
by monotone convergence of measures. Therefore $\rho_n\to\rho$
in both spaces by domination, and the conditional repulsions converge
to $\ve$ by integrability. At fixed $n$ add independent centred isotropic
Gaussian displacements to the coordinates. The smoothed density is
strictly positive and Schwartz. By Newton's theorem the expected
repulsion cannot increase, since the difference of two displacements
is radial. Hence the upper bound for the smoothed Hartree energy may
use the unsmoothed conditional repulsion. Send the Gaussian width to
zero and then $n$ to infinity. In each limit both density norms
converge, and the Hartree energy is continuous by interpolation to
$L^{6/5}$ and the Hardy--Littlewood--Sobolev inequality.
Dividing the energy inequality by $c$ proves the theorem.
\end{proof}

\appendix
\section{Polynomial certificates}\label{poly}
Here are details allowing the finite checks without any particular
software. For $p(u)=\sum_{j=0}^n p_j u^j$ on $[0,1]$ use coefficients
\[
 b_i=\sum_{j=0}^i p_j\binom{i}{j}\big/\binom{n}{j}\quad(0\le i\le n).
\]
Then $p=\sum_i b_i\binom ni u^i(1-u)^{n-i}$; nonnegative coefficients
suffice. Use the same conversion in each variable on a square.

\paragraph{Scalar comparison.}
The maximum of $bh-\epsilon h^2$ for $0\le h\le1$ is
$b^2/(4\epsilon)$ for $b\le2\epsilon$ and $b-\epsilon$ otherwise.
For $x\ge1$ use $1-\epsilon+\lambda\ge1/(4\epsilon)$.
For $0<x\le1$ and $0<b\le2\epsilon$, the right side of
\eqref{scalar} minus $\epsilon h^2$, divided by $b^2$, is nonincreasing
in $b$; $b=0$ is immediate. It remains to check on $2\epsilon\le b\le1$,
$0\le x\le1$ the polynomial
\[
 x^2[(1-\epsilon+\lambda x)b^2-b+\epsilon]
 +(1-x)^2(1-b^2)[1-\epsilon+\lambda(x+2)].
\]
For each $i,j=0,\ldots,7$ substitute
$b=2\epsilon+(1-2\epsilon)(i+u)/8$, $x=(j+v)/8$.
The minimum of the $64\cdot3\cdot4$ coefficients after the conversion
above, with degrees $(2,3)$ in $(u,v)$, is zero.

\paragraph{Charge layers.}
The first term of \eqref{layer}, by integration, is
\[
 \begin{cases}
 \dfrac{z^6}{4}\left[3(4/5-\tau+\tau^5/5)
                 -z^3(\tau^{-1}-\tau)^2\right],&0\le z\le\tau,\\[4pt]
 \dfrac35 z^6-\dfrac{27}{28}z^7+\dfrac12 z^9
 -\dfrac{27}{220}z^{11}-\dfrac{\tau^7}{28}+\dfrac{\tau^{11}}{44},
 &\tau\le z\le1 .
 \end{cases}
\]
For the integral subtracted from this term use $s=y^3$, so it is the
integral from $0$ to $z$ of $3y^4[(1-\epsilon)A(y^3)+\epsilon C(y^3)]$.
After also subtracting the endpoint term the following table gives
the minimum Bernstein coefficients, using continuous extension at zero:
\[
\begin{array}{c|c|c|c}
 \text{polynomial}&z&\text{degree}&\min b_i\\ \hline
 P(z)/z^6&\tau u&8&13137/5378240\\
 P(z)&\tau+(1-\tau)u&14&10470966581/696019013536000
\end{array}
\]
All of these checks use only rational coefficients.

\section{A finite lower sum for the excess mass}\label{sum}
For $u=(B_*-a)\theta$, $v=a\theta$ we have $u>v$. The formula from
summing the two spherical caps at centre distance $2$ is
\[
 f_c(\theta,a)=
 \begin{cases}
 1,&u\ge2+v,\\
 0,&u+v\le2,\\
 (u+v-2)^2[4+4(u+v)-3(u-v)^2]/(32v^3),&\text{otherwise}.
 \end{cases}
\]
It is nondecreasing in $\theta$ by scaling both radii to fix the balls'
sizes and decreasing their centre distance (slice parallel to the line
of centres). It is nonincreasing in $a$: represent the fraction using
a point $2e_1+a\theta w$ with $|w|\le1$ uniform. When $a$ decreases
the point moves by at most the increase in the receiving radius.

Keep only $[2/B_*,1]\times[9/50,\tau]$ and divide each interval
into $96$ equal parts. For each rectangle $[t,T]\times[a,b]$ form
\begin{align*}
 k&=\frac{(T-t)(b-a)(1-b^4) f_c(t,b)}{2 T^5(B_*-a)^3},
 &G&=1-T^3, &H&=D_*/a^3,\\
 M&=T^2\frac{1+\lfloor 10^{12}\sqrt{B_*/a^3}\rfloor}{10^{12}},
 &l&=\min(1,\max(0,(G-0.24M)/H)).
\end{align*}
For $z\ge0$ the contribution is at least $k[l(2G-Hl)-2lMz]$:
use this fixed $l$ in the maximum, or use zero when the bracket
is negative. For reproducibility, sum the following integers separately
over the rectangles:
\[
 R=\sum\lfloor 10^{15} k l(2G-Hl)\rfloor,\qquad
 S=\sum\lceil 10^{15}\,2klM\rceil .
\]
The floor in $M$ is the integer square root of
$\lfloor10^{24} B_*/a^3\rfloor$. Partial sums including all columns
and the indicated number of rows in order of increasing $t$ are
\[
 \begin{array}{r|r|r}
 \text{rows}&R&S\\\hline
 24&12809178230&44447838725\\
 48&15260826731&53903994420\\
 96&15260826731&53903994420
 \end{array}
\]
Thus $\mathcal F(z)\ge 10^{-15}(R-Sz)_+\ge10^{-6}(15.25-54z)_+$.

\section*{Disclosure and scope}
The submitting contributor, yong Li, proposed the research direction
and requested review. OpenAI's ChatGPT/Codex generated the mathematical
arguments, the numerical checks and the manuscript. Separate AI agent
sessions examined parts of the argument. The contributor reports not
understanding the proof. No human verification, external peer review
or formal verification of this result is claimed. The finite arithmetic
checks are not proofs of the analytic reductions. Any formal verification
associated with \cite{P} does not cover this paper.

\end{document}